\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.88in,centering,
  headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{tikz-cd}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,72,101}
\usepackage[unicode,colorlinks=true,allcolors=linkink,hyperfootnotes=false,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksdepth=1,
  pdftitle={Stabilization of connective prestable motives},
  pdfsubject={Full faithfulness of stabilization on connective prestable motives},
  pdfkeywords={prestable motives, stabilization, localizing invariants, algebraic K-theory}
]{hyperref}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -.8ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\makeatother
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\Needspace{4\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\step}[1]{\par\Needspace{3\baselineskip}\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ad}{\mathrm{ad}}
\newcommand{\idem}{\mathrm{idem}}
\newcommand{\ex}{\mathrm{ex}}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\Add}{\Cat_{\ad}^{\idem}}
\newcommand{\Perf}{\Cat^{\mathrm{perf}}}
\newcommand{\Mot}{\mathrm{Mot}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\T}{\mathcal T}
\newcommand{\KM}{\mathcal K_M}
\newcommand{\Ps}{\mathcal P_{\Sigma}}
\newcommand{\Pc}{P^{\mathrm c}}
\newcommand{\Uc}{U^{\mathrm c}}
\newcommand{\Kcn}{K^{\mathrm{cn}}}
\newcommand{\Kcont}{K^{\mathrm{cont}}}
\newcommand{\Fl}{\mathrm{Fl}^{\oplus}}
\newcommand{\HH}{\mathcal H}
\newcommand{\BB}{\mathcal B}
\newcommand{\CC}{\mathcal C}
\newcommand{\DD}{\mathcal D}
\newcommand{\EE}{\mathcal E}
\newcommand{\JJ}{\mathcal J}
\newcommand{\RR}{\mathcal R}
\newcommand{\diagR}{\mathsf R}
\newcommand{\VV}{\mathcal V}
\newcommand{\cproj}{\mathrm{cproj}}
\newcommand{\yhat}{\widehat y}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Calk}{Calk}
\DeclareMathOperator{\thick}{thick}
\DeclareMathOperator{\cofib}{cofib}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\middleterm}{mid}
\DeclareMathOperator*{\colim}{colim}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Stabilization of connective prestable motives\par}
  \vspace{0.65em}
  {\small December 9, 2026 \quad\textperiodcentered\quad Revised December 13, 2026\par}
\end{center}
\vspace{0.15em}
\begin{quotation}
\small\noindent
\textbf{Abstract.}
Let \(F\) denote stabilization from prestable motives to absolute
localizing motives. We prove that the canonical map of spectra
\(\operatorname{Hom}(X,Y)\to\operatorname{Hom}(FX,FY)\) is an equivalence
for every prestable motive \(X\) and every connective prestable motive \(Y\).
In particular, the restriction of \(F\) to connective prestable motives
is fully faithful, answering Question~7.31 of Levy, Liang and Sosnilo.
We first compute the adjunction unit on the motive \(P(B)\) of an
additive category \(B\) by comparing the additive and stable Calkin
constructions. To pass to extensions, we prove that the fiber of every
map \(P(C)\to\Sigma P(B)\) is again the motive of an additive category
if \(C\) is \(\omega_1\)-compact. The key step is to express this
map as an index of square-zero modules using Efimov's formula for maps
of localizing motives.
\end{quotation}

\section{The stabilization question}\label{sec:intro}

Levy, Liang and Sosnilo identify the mapping spectrum from the
prestable motivic unit to the motive of an additive category with the
nonconnective \(K\)-theory of its stable envelope \cite[Theorem~7.17]{LLS}.
For more general sources, Efimov's formula for maps out of the motive of
an \(\omega_1\)-compact stable category \cite[Theorem~0.4]{Ef} suggests
computing mapping spectra by stabilization.

Levy, Liang and Sosnilo ask whether stabilization is fully faithful
on connective prestable motives \cite[Question~7.31]{LLS}.
We prove that the comparison of mapping spectra from \(X\) to \(Y\)
is an equivalence whenever \(Y\) is connective, with no restriction on \(X\).

All categories are \((\infty,1)\)-categories. Write \(\Add\) and \(\Perf\)
for the categories of small idempotent-complete additive and stable categories,
with additive and exact functors, respectively. The stable envelope of
\(A\in\Add\) is characterized by
\[
  \Fun^{\ex}(\Stab A,D)\simeq\Fun^{\ad}(A,D_{\ad})
  \qquad(D\in\Perf),
\]
where \(D_{\ad}\) is the underlying additive category. Write
\[
  P\colon\Add\longrightarrow M=\Mot_{\mathrm{pst}},
  \qquad
  U\colon\Perf\longrightarrow N=\Mot^{\mathrm{loc}}
\]
for the universal finitary localizing invariants. We work over the
absolute base \(\Sp\). Since stabilization preserves short exact sequences
\cite[Lemma~2.1.21]{ES}, it induces an adjunction
\begin{equation}\label{eq:adj}
  F\colon M\rightleftarrows N\colon G,
  \qquad FP(A)\simeq U(\Stab A).
\end{equation}
Let \(\eta\) and \(\epsilon\) denote the unit and counit. We call a motive
\emph{represented} if it is equivalent to some \(P(A)\).
The connective part \(M_{\geq 0}\) is generated by represented motives
under small colimits and extensions \cite[Definition~7.26]{LLS}.

\begin{theorem}\label{thm:main}
For every \(Y\in M_{\geq 0}\), the unit \(\eta_Y\colon Y\to GFY\)
is an equivalence. Thus for every \(X\in M\) and \(Y\in M_{\geq 0}\)
the canonical map of spectra
\[
  \Hom_M(X,Y)\longrightarrow\Hom_N(FX,FY)
\]
is an equivalence. In particular, \(F|_{M_{\geq 0}}\) is fully faithful.
\end{theorem}

\begingroup
\renewcommand{\thefootnote}{}
\makeatletter
\renewcommand{\@makefntext}[1]{\noindent#1}
\makeatother
\footnotetext{\textit{2020 Mathematics Subject Classification.} 18N60.\par
\noindent\textit{Key words and phrases.} Prestable motives, stabilization,
localizing invariants, algebraic \(K\)-theory.}
\endgroup

\Needspace{11\baselineskip}
\topic{Computing maps between represented motives}
Suppose \(C\) is \(\omega_1\)-compact in \(\Add\) and
\(B\in\Add\) is arbitrary. Combining Theorem~\ref{thm:main} with
Efimov's formula \cite[Theorem~0.4]{Ef} gives
\[
   \Hom_M(P(C),P(B))\simeq
   \Omega^2 K\bigl(\Fun^{\ex}(\Stab C,\Calk^2(\Stab B))\bigr).
\]
Here \(K\) denotes nonconnective \(K\)-theory and \(\Calk^2\) denotes
two applications of the stable Calkin construction of Section~\ref{sec:unit}.
The compactness hypothesis passes to \(\Stab C\) because the forgetful
functor \(D\mapsto D_{\ad}\) preserves filtered colimits.

\topic{Strategy of the proof}
The definition of \(M_{\geq 0}\) allows arbitrary colimits, and
adjunction alone gives no reason for \(G\) to preserve them.
We will show that \(G\) preserves \(\kappa\)-filtered colimits for
\(\kappa=\omega_1\). It will therefore suffice to obtain all connective
motives from represented ones using just these colimits and retracts.

First we compute \(GU(\Stab B)\) for an additive category \(B\).
Efimov's formula for maps of localizing motives gives a sequential
colimit built from iterated stable Calkin categories. In
Sections~\ref{sec:index} and~\ref{sec:unit} we construct an index for
square-zero modules that compares this sequence with its additive
counterpart. The comparison gives an inverse to \(\eta_{P(B)}\)
(Proposition~\ref{prop:unit}).

The key to the passage to extensions is the boundary map. An extension
of \(P(C)\) by \(P(B)\) fits into a triangle
\[
  P(B)\longrightarrow Y\longrightarrow P(C)
      \xrightarrow{\,f\,}\Sigma P(B).
\]
Thus \(Y\simeq\fib(f)\). We will prove that \(Y\) is represented whenever
\(C\) is \(\kappa\)-compact, with no compactness assumption on \(B\)
(Theorem~\ref{thm:fiber}). The order of the argument matters here.
Since \(\Sigma P(B)\) is itself represented, Proposition~\ref{prop:unit}
already lets us recognize \(f\) after stabilization. Sections~\ref{sec:stable}
and~\ref{sec:double} use this observation to express \(f\) as an index.
Section~\ref{sec:fiber} then constructs an additive category representing
its fiber.

Finally, in Section~\ref{sec:extensions} we show that the
\(\kappa\)-compact retracts of represented motives generate \(M_{\geq 0}\)
under \(\kappa\)-filtered colimits. The unit equivalence follows.

\topic{Conventions}
We write \(\Hom\) for mapping spectra in stable categories and
\(\Map\) for mapping spaces. A superscript \(\kappa\) denotes
\(\kappa\)-compact objects, and a superscript \(\omega\) denotes
compact objects. Throughout, \(\kappa=\omega_1\).

\section{The index of a square-zero module}\label{sec:index}

Let \(A\in\Add\) and let \(\sigma\) be an automorphism of \(A\).
We use the same letter for the induced automorphism of \(\Stab A\).
Our index will take values in
\begin{equation}\label{eq:H}
  H(A,\sigma)=\cofib\bigl(1+P(\sigma)\colon P(A)\longrightarrow P(A)\bigr).
\end{equation}
The plus sign comes from the square-zero monad \(T=\id\oplus\sigma\).
The free module on \(a\) has underlying object \(a\oplus\sigma a\),
so on motives the composite of the free and forgetful functors is
\(1+P(\sigma)\). To pass to a quotient, we need a natural nullhomotopy
after mapping to \(H(A,\sigma)\), including on retracts of free modules.

The multiplication of \(T\) on \(\Stab A\) is zero on \(\sigma^2\).
Let \(W\) be the full additive category of \(T\)-modules whose underlying
objects lie in \(A\), and let \(J\subset W\) consist of retracts of
free modules on objects of \(A\). In the stable category of \(T\)-modules
form the idempotent-completed Verdier quotient
\begin{equation}\label{eq:T}
  \T(A,\sigma)=\bigl(\thick(W)/\thick(J)\bigr)^{\idem}.
\end{equation}
An equivariant additive functor acts on \(W\), \(J\) and \(\T\).
We omit \(A\) and \(\sigma\) when they are clear.

\begin{lemma}\label{lem:quot}
The canonical additive functor
\((W/J)^{\idem}\longrightarrow\T(A,\sigma)_{\ad}\) is an equivalence.
\end{lemma}

\begin{proof}
Write \(v\) for the forgetful functor. On the free module \(T(a)\),
the ideal acts by the map
\(\sigma a\oplus\sigma^2a\to a\oplus\sigma a\) that identifies the
first summand of the source with the second summand of the target and
kills the other summand. This module is also cofree on \(\sigma a\).
Hence, for \(w\in W\) and \(j\in J\), the ambient mapping spectra
from \(w\) to \(j\) and from \(j\) to \(w\) are connective. Indeed, the
free and cofree adjunctions exhibit them as retracts of mapping spectra
between objects of \(A\) in \(\Stab A\).

\step{Full faithfulness}
Put \(\BB=\thick(W)\) and let \(\JJ\) be the spectral category on the
objects of \(J\) with their ambient mapping spectra. For \(x,y\in W\)
the spectrum of factorizations through \(J\) is the coend
\[
  I_J(x,y)=
  \Hom_{\BB}(-,y)|_{\JJ}\otimes_{\JJ}\Hom_{\BB}(x,-)|_{\JJ}.
\]
Composition gives a cofiber sequence
\[
  I_J(x,y)\longrightarrow\Hom_{\BB}(x,y)
           \longrightarrow\Hom_{\T}(x,y).
\]
Indeed, in \(\Ind\BB\) we localize \(y\) away from \(J\) by taking
the cofiber of the evaluation map from the extension of its restriction
to \(\JJ\). Mapping out of the compact object \(x\) gives the sequence
above.

All terms of the bar construction for \(I_J(x,y)\) are connective by
the two adjunctions. The additive quotient formula
\cite[Theorem~2.1.6 and Corollary~2.1.7]{ES} therefore uses the same
coend, with target \(\tau_{\geq 0}\Hom_{\BB}(x,y)\).
Its cofiber is \(\tau_{\geq 0}\Hom_{\T}(x,y)\), as required.

\step{Essential surjectivity}
Since \(I_J(x,y)\) is connective, every class in
\(\pi_0\Hom_{\T}(x,y)\) lifts to a map \(a\colon x\to y\) in \(W\).
Let \(d_x\colon x\to I_x\) be the unit into the cofree module on \(v(x)\).
Then \(I_x\in J\) and \(v(d_x)\) is a split inclusion. It follows that
\[
  \cofib\bigl((a,d_x)\colon x\longrightarrow y\oplus I_x\bigr)
\]
belongs to \(W\) and represents the cofiber of \(a\) in \(\T\).
Similarly \(\cofib(d_x)\) represents \(\Sigma x\), and the fiber of the
free-module counit \(T(v(x))\to x\) represents \(\Omega x\).
Thus the image of \(W\) is closed under finite stable constructions.
Taking retracts gives all of \(\T\).
\end{proof}

\topic{The filtration of a free module}
Let \(\Fl_k A\) denote the category of split \(k\)-step filtrations in
\(\Stab A\) with graded pieces in \(A\). We require a splitting to
exist, but we do not choose one. Morphisms are arbitrary maps of
filtrations.

Extension of scalars along \(T\to\id\) sends \(T(a)\) to \(a\).
It restricts to a functor \(z\colon J\to A\) and extends to an exact
functor \(\thick(J)\to\Stab A\). One can compute this extension after
Ind-completion and then restrict to the thick subcategory generated by
the free modules. The square-zero ideal gives a natural filtration
\begin{equation}\label{eq:filtration}
  \sigma z\longrightarrow v|_J\longrightarrow z .
\end{equation}
It is split on each underlying object, first on free modules and then
on their retracts.

\begin{proposition}\label{prop:index}
There is a natural index map
\(\lambda_A\colon P(\T(A,\sigma)_{\ad})\to H(A,\sigma)\).
Its stabilization factors naturally as
\[
  FP(\T_{\ad})\xrightarrow{\mathrm{evaluation}}U(\T)
             \xrightarrow{\ell_A}FH(A,\sigma).
\]
\end{proposition}

\begin{proof}
Taking graded pieces identifies \(P(\Fl_2 A)\) with
\(P(A)\oplus P(A)\) by the split exact decomposition into steps.
The inverse sends a pair to its split filtration. Under this
identification the middle-term functor induces addition. Applied to
\eqref{eq:filtration}, this gives the homotopy in the square
\[
\begin{tikzcd}[column sep=large,row sep=large]
 P(J) \arrow[r] \arrow[d,"P(z)"'] &
 P(W) \arrow[d,"P(v)"]\\
 P(A) \arrow[r,"1+P(\sigma)"'] & P(A).
\end{tikzcd}
\]
The map on horizontal cofibers is \(\lambda_A\) by Lemma~\ref{lem:quot}.

The filtration extends to an exact triangle on \(\thick(J)\).
Repeating the construction with \(U\) on \(\thick(J)\) and
\(\thick(W)\) gives \(\ell_A\). The exact functors
\(\Stab J\to\thick(J)\) and \(\Stab W\to\thick(W)\) respect these
filtrations and induce evaluation on the quotients. Applying \(U\)
to this map of quotient diagrams gives the claimed factorization.
\end{proof}

\topic{Compatibility with the Waldhausen construction}
For \(D\in\Perf\) let \(S_\bullet D\) denote its Waldhausen simplicial
category of filtrations. Define
\begin{equation}\label{eq:KM}
  \KM(D)=\Omega\big|P((S_\bullet D)_{\ad})\big|.
\end{equation}
Evaluation \(\Stab((S_kD)_{\ad})\to S_kD\) in each degree and
additivity for stable filtrations give a map
\(e_D\colon F\KM(D)\to U(D)\).
The one-simplices give a natural map \(P(D_{\ad})\to\KM(D)\).

\begin{lemma}\label{lem:wald}
The index extends naturally to a map
\[
  \widetilde\lambda_A\colon\KM(\T(A,\sigma))\longrightarrow H(A,\sigma),
  \qquad F\widetilde\lambda_A\simeq\ell_A e_{\T(A,\sigma)} .
\]
Its restriction along the one-simplices is \(\lambda_A\).
\end{lemma}

\begin{proof}
We first compare square-zero modules in filtrations with filtrations
of square-zero modules. The \(i\)-th step functor inserts an object at
position \(i\), with zeroes before it and identity maps thereafter.
Its right adjoint is evaluation at \(i\). These adjunctions give
\[
  \Stab(\Fl_k A)\simeq S_k(\Stab A).
\]
Indeed, the mapping spectrum between two steps is either zero or the
mapping spectrum between their coefficients, and the steps generate the
stable target by successive cofibers and retracts.

The monad acts pointwise, so its modules are diagrams of modules.
Evaluation gives an exact functor
\[
   \T(\Fl_k A,\sigma)\longrightarrow S_k\T(A,\sigma).
\]
Step insertion and evaluation preserve free modules and their retracts.
Their adjunctions descend to the quotients, giving equivalences on mapping
spectra between steps. Every filtered module defining an object of
\(W(\Fl_k A)\) is a successive extension of the steps of its graded
modules. These graded modules belong to \(W(A)\) because the underlying
filtration splits. Thus the steps generate both sides, and the functor
is an equivalence. It respects restriction, insertion of zero steps
and passage to quotient filtrations, so the equivalences are simplicial.

Now apply Proposition~\ref{prop:index} degree by degree to \(\Fl_\bullet A\).
Sending a tuple to its partial direct sums maps the bar construction
for direct sum to \(\Fl_\bullet A\). The split decompositions into
steps give motivic equivalences in each degree. Consequently
\[
  \Omega\big|H(\Fl_\bullet A,\sigma)\big|\simeq H(A,\sigma).
\]
Realizing and looping the index gives \(\widetilde\lambda_A\), with
the stated restriction in degree one. After applying \(F\), the stable
index is a map between the additive deloopings of \(U(\T)\) and
\(FH(A,\sigma)\). Its degree-one map is \(\ell_A\), which proves
the factorization.
\end{proof}

\section{The unit on represented motives}\label{sec:unit}

Fix \(B\in\Add\). To invert the unit on \(P(B)\) we will compare two
sequences of categories. One gives successive suspensions of \(P(B)\)
by the index of Section~\ref{sec:index}. The other computes
\(GU(\Stab B)\) by stable evaluation. We use the connecting maps of the
localization sequences throughout, so that the two calculations use
compatible suspension equivalences.

\topic{The two Calkin constructions}
For \(A\in\Add\), let \(A^+\) be obtained by freely adjoining countable
coproducts and retracts while preserving finite sums. For \(D\in\Perf\)
we instead use the stable enlargement \(D^+=(\Ind D)^\kappa\). Write
\[
   QA=(A^+/A)^{\idem},\qquad
   \Calk(D)=(D^+/D)^{\idem}.
\]
The Eilenberg swindle on each enlargement and the two localization
sequences give
\begin{equation}\label{eq:swindle}
 \begin{aligned}
   P(A^+)&\simeq 0, & P(QA)&\simeq\Sigma P(A),\\
   U(D^+)&\simeq 0, & U(\Calk(D))&\simeq\Sigma U(D).
 \end{aligned}
\end{equation}
For the additive construction see
\cite[Proposition~6.14, Definition~7.12 and Theorem~7.18]{LLS}.

Start the two sequences with \(A_0=\bigoplus_{m\in\mathbb Z}B\),
whose objects have finite support, and \(D_0=\Stab B\). Set
\[
  A_{n+1}=QA_n,\qquad D_{n+1}=\Calk(D_n)\qquad(n\geq 0).
\]
The shift \(\sigma\) from summand \(m\) to summand \(m+1\) acts on
\(A_0\) and hence on every \(A_n\).

To see why we introduce the shifted copies of \(B\), let
\(e_m\colon P(B)\to P(A_0)\) be the \(m\)-th inclusion.
The signed projection \(p\) defined by \(pe_m=(-1)^m\id\)
kills \(1+P(\sigma)\) and satisfies \(pe_0=\id\).
In fact the map
\[
  \bigl(1+P(\sigma),e_0\bigr)\colon
  P(A_0)\oplus P(B)\longrightarrow P(A_0)
\]
is invertible. The relation \(e_{m+1}=(1+P(\sigma))e_m-e_m\)
expresses every \(e_m\) in the new basis by a finite recursion from
\(e_0\), in either direction. Thus \(p\) identifies \(H(A_0,\sigma)\)
with \(P(B)\), and \eqref{eq:swindle} gives
\begin{equation}\label{eq:towers}
  H(A_n,\sigma)\simeq\Sigma^nP(B),\qquad
  U(D_n)\simeq\Sigma^n FP(B) \qquad(n\geq 0).
\end{equation}

\begin{lemma}\label{lem:b}
There are exact functors \(b_n\colon D_n\to\T(A_n,\sigma)\) for which
\[
  \ell_{A_n}U(b_n)\colon U(D_n)\longrightarrow FH(A_n,\sigma)
\]
is the equivalence given by \eqref{eq:towers}. These comparisons are
compatible with the suspension maps in the two sequences.
\end{lemma}

\begin{proof}
For \(n=0\), put the trivial module structure on the copy of \(B\)
in summand zero. The resulting additive functor extends to an exact
functor \(b_0\) on \(\Stab B\). Forgetting the module structure and
applying the signed projection gives the identity on this summand.
Proposition~\ref{prop:index} therefore identifies
\(\ell_{A_0}U(b_0)\) with the identity of \(U(D_0)\).

\step{Countable coproducts}
For the induction we need \(\T(A',\sigma)\) to admit countable
coproducts whenever \(A'\) does. The sum of a countable family of
objects of \(A'\) remains a coproduct in \(\Stab A'\). To check the
mapping-spectrum identity, first test it on targets in \(A'\), where
both spectra are connective and the identity holds on mapping spaces.
Both sides are exact in the target and preserve retracts, so the
identity extends to the stable envelope. The monad \(T\) preserves
these sums. Thus \(W(A')\) has countable coproducts computed on underlying
objects, and \(J(A')\) is closed under them.

By Lemma~\ref{lem:quot}, for \(w,w'\in W(A')\) the group
\(\pi_0\Hom_{\T}(w,w')\) is \(\pi_0\Map_W(w,w')\) modulo maps
factoring through \(J\). A map \(\bigoplus_i w_i\to w'\) factors
through \(J\) exactly when every component does. Indeed, given
factorizations through \(j_i\in J\), take the intermediate object
\(\bigoplus_i j_i\). This proves the coproduct identity on \(\pi_0\).
Every shift of \(w'\) has a representative in \(W\) by
Lemma~\ref{lem:quot}, so the same argument applies to all homotopy
groups. Passing to retracts in the sources and target proves the claim.

\step{The induction}
The functor \(b_n\) followed by the map to \(\T(A_n^+,\sigma)\)
extends to an exact functor \(b_n^+\) preserving countable colimits.
Indeed, \(D_n^+\) freely adjoins countable colimits and retracts to
\(D_n\) relative to its finite colimits. We obtain the first two
vertical arrows of the diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 D_n \arrow[r] \arrow[d,"b_n"'] &
 D_n^+ \arrow[r] \arrow[d,"b_n^+"] &
 D_{n+1} \arrow[d,"b_{n+1}"]\\
 \T(A_n,\sigma) \arrow[r] &
 \T(A_n^+,\sigma) \arrow[r] &
 \T(A_{n+1},\sigma).
\end{tikzcd}
\]
The composite from \(D_n\) to the lower right corner is canonically
zero by \(A_n\to A_n^+\to QA_n\). Use this nullhomotopy to descend
the composite from \(D_n^+\) through \(D_n^+/D_n\), then extend over
retracts. This defines \(b_{n+1}\).

By construction the diagram respects the specified nullhomotopies
of the two rows. Apply \(U\) and then the natural index \(\ell\) to
the lower row. This gives a map from the stable Calkin sequence in
motives to the sequence obtained by applying \(FH\) to the additive
Calkin construction. Both middle terms vanish by \eqref{eq:swindle},
so the last comparison is the suspension of the first. This completes
the induction.
\end{proof}

\topic{Stable evaluation}
The next lemma identifies the right adjoint on a stable motive. We
will need the identification by evaluation, including its compatibility
with the transition maps.

\begin{lemma}\label{lem:telescope}
For \(D\in\Perf\), with \(\Calk^0(D)=D\), stable evaluation induces
an equivalence
\[
  \colim_{n\geq 0}\Omega^n\KM(\Calk^n(D))
     \xrightarrow{\ \simeq\ } GU(D).
\]
\end{lemma}

\begin{proof}
Use the presentation of \(M\) as a localization of spherical spectral
presheaves on \((\Add)^\omega\) from \cite[Remark~7.6]{LLS}.
Before localization the spectral Yoneda object giving \(P(A)\) has
value at a compact \(C\) the connective spectrum associated to the
group completion of \(\Fun^{\ad}(C,A)^\simeq\) under direct sum.
For \(A=(S_kD)_{\ad}\), the functor category is
\(S_k\Fun^{\ex}(\Stab C,D)\). Group completion commutes with
realization, and the realization of the cores of the Waldhausen
construction is connected because degree zero is trivial. After
realization and looping, the presheaf therefore has value
\[
   \Kcn\bigl(\Fun^{\ex}(\Stab C,D)\bigr)
\]
at \(C\), where \(\Kcn\) denotes connective \(K\)-theory.
Localization is exact and preserves realizations, so this presheaf
localizes to \(\KM(D)\).

Write \(E_n=\Calk^n(D)\) and \(S=\Stab C\). Using the connecting
equivalences \(U(E_n)\simeq\Sigma^nU(D)\), evaluation gives
\begin{equation}\label{eq:eval}
  \Omega^n\Kcn\bigl(\Fun^{\ex}(S,E_n)\bigr)
        \longrightarrow\Hom_N(U(S),U(D)).
\end{equation}
Explicitly, pass from connective to nonconnective \(K\)-theory, use
corepresentability by the motivic unit \cite[Theorem~9.8]{BGT}, and
pair with \(U(S)\) by evaluation. By additivity this is also the map
obtained by applying \(U\) to evaluation on Waldhausen filtrations.
After localization its adjoint is the desuspension of \(e_{E_n}\).

The sequence \(E_n\to E_n^+\to E_{n+1}\) with its specified
nullhomotopy gives the transition in \eqref{eq:eval}. Indeed,
\(\Fun^{\ex}(S,E_n^+)\) has pointwise countable sums, so its
\(K\)-theory vanishes. We thus have a map from the suspension of the
undelooped \(n\)-th term to the next term. Evaluation respects these
maps by naturality.

For \(n\geq 2\), apply Efimov's formula
\cite[Theorems~0.4 and~4.3(i)]{Ef} with source \(S\) and target
\(E_{n-2}\). The source is \(\kappa\)-compact since the right adjoint
\(D\mapsto D_{\ad}\) to \(\Stab\) preserves filtered colimits. The
same evaluation induces an equivalence
\[
  \Omega^2 K\bigl(\Fun^{\ex}(S,E_n)\bigr)
      \xrightarrow{\ \simeq\ }\Hom_N(U(S),U(E_{n-2})),
\]
where \(K\) is nonconnective \(K\)-theory. Looping \(n-2\) more times
shows that \eqref{eq:eval} is an isomorphism on \(\pi_i\) whenever
\(i\geq -n\), since \(i+n\geq 0\) is precisely the range in which
the connective cover agrees with \(K\). Every fixed degree is in
this range eventually. The colimit is therefore a pointwise equivalence
to the presheaf of \(GU(D)\), whose value at \(C\) is the right side
of \eqref{eq:eval} by adjunction. Localizing proves the lemma.
\end{proof}

\begin{proposition}\label{prop:unit}
The unit \(P(B)\to GFP(B)\) is an equivalence for all \(B\in\Add\).
\end{proposition}

\begin{proof}
For each \(n\) form the composite
\[
 \KM(D_n)\xrightarrow{\KM(b_n)}\KM(\T(A_n,\sigma))
      \xrightarrow{\widetilde\lambda_{A_n}} H(A_n,\sigma)
      \simeq\Sigma^nP(B).
\]
These maps respect the transitions
\(\Sigma\KM(D_n)\to\KM(D_{n+1})\). To see this, apply Waldhausen
filtrations to the diagram in Lemma~\ref{lem:b}, with its chosen
nullhomotopies, and then apply Lemma~\ref{lem:wald}. On the source
side the middle term vanishes because the flag categories of \(D_n^+\)
have countable sums. On the target side it vanishes by
\eqref{eq:swindle}. The maps on cofibers give the compatibility.
After desuspending and taking the colimit, Lemma~\ref{lem:telescope}
gives a map
\[
  r\colon GU(D_0)\longrightarrow P(B).
\]

The inclusion \(B\to(D_0)_{\ad}\) and the one-simplices give a map
\(P(B)\to\KM(D_0)\). Its composite with the stage-zero map to
\(GU(D_0)\) is the unit, since its adjoint is \(U(\id_{D_0})\).
On these one-simplices the index is the signed projection on
summand zero. Hence \(r\eta_{P(B)}\simeq\id\).

For the other composite, we claim \(Fr\simeq\epsilon_{U(D_0)}\).
The point is that the factorization of Lemma~\ref{lem:wald} is
natural in the whole diagram of Lemma~\ref{lem:b}, including the
nullhomotopies used to define its transitions. It therefore gives a
factorization \emph{of sequential diagrams}
\[
  \bigl(\Omega^nF\KM(D_n)\bigr)_n
     \xrightarrow{(\Omega^n e_{D_n})_n}
  \bigl(\Omega^n U(D_n)\bigr)_n
     \xrightarrow{\ \simeq\ }
  \bigl(\Omega^n FH(A_n,\sigma)\bigr)_n .
\]
The second map is induced by \(\ell_{A_n}U(b_n)\). By
Lemma~\ref{lem:b} and \eqref{eq:towers}, it identifies the middle
and right diagrams with the constant diagram on \(U(D_0)\).
The colimit of the first map is the adjoint of the equivalence in
Lemma~\ref{lem:telescope}, hence the counit under that identification.
The colimit of the composite is \(Fr\), proving the claim.
Naturality of the unit and the triangle identity now give
\[
  \eta_{P(B)}r
     \simeq GF(r)\eta_{GU(D_0)}
     \simeq G(\epsilon_{U(D_0)})\eta_{GU(D_0)}
     \simeq\id. \qedhere
\]
\end{proof}

\section{Representing a stable class by an exact functor}\label{sec:stable}

Consider a boundary map \(P(C)\to\Sigma P(B)\) with \(C\)
\(\kappa\)-compact. Its stabilization is a map into the motive of a
Calkin category. Efimov's formula expresses its homotopy class as an
element of the continuous \(K_0\) of an internal Hom. To apply the
index, we need an exact functor. We replace the internal Hom by a
compactly generated category with the same motive, represent the
class by one object, and evaluate that object to obtain the functor.

Write \(\Uc\) for the continuous extension of \(U\) to dualizable
presentable stable categories and strongly continuous functors.
A functor is \emph{strongly continuous} if it preserves colimits and
has a colimit-preserving right adjoint. For compactly generated \(V\)
we have \(\Uc(V)\simeq U(V^\omega)\). Write \(\Kcont\) for continuous
\(K\)-theory.

\topic{The stable double}
For dualizable stable \(V\), put \(I(V)=\Ind(V^\kappa)\).
The colimit functor \(c_V\colon I(V)\to V\) has a fully faithful left
adjoint \(\yhat_V\). Let \(q\colon I(V)\to I(V)/V\) be the quotient by
this embedding. Define the double and its second axis by
\begin{equation}\label{eq:double}
  \Lambda V=I(V)\times_{I(V)/V} I(V),
  \qquad i_V(v)=(0,\yhat_V v).
\end{equation}
Since \(q\) is a strongly continuous localization, the pullback of
the underlying presentable categories computes this pullback of
dualizable categories.

\begin{lemma}\label{lem:stable-double}
The double \(\Lambda V\) is compactly generated. Its second axis induces
\[
  \Uc(i_V)\colon\Uc(V)\xrightarrow{\ \simeq\ }U((\Lambda V)^\omega).
\]
For every strongly continuous \(g\colon V\to V'\), the functor
\(\Lambda(g)\) preserves compact objects and
\(\Lambda(g)i_V\simeq i_{V'}g\). These comparisons are natural in
transformations of \(g\) and respect exact triangles of such functors.
\end{lemma}

\begin{proof}
The right adjoint to the diagonal \(I(V)\to\Lambda V\) sends
\((x_0,x_1,qx_0\simeq z\simeq qx_1)\) to
\[
  x_0\times_{q^Rz} x_1 .
\]
It preserves colimits because \(q^R\) does and finite limits commute
with colimits in stable categories. It also detects zero. Applying \(q\)
to the pullback recovers \(z\), and for \(z=0\) the pullback is
\(x_0\oplus x_1\). Hence the diagonal images of compact generators
of \(I(V)\) compactly generate \(\Lambda V\).

The first projection \(\Lambda V\to I(V)\) has fully faithful,
colimit-preserving right adjoint \(x\mapsto(x,q^R qx)\). Its kernel is
the second axis. Since \(V^\kappa\) admits countable sums, the swindle
gives \(\Uc(I(V))\simeq U(V^\kappa)\simeq 0\). The localization
sequence proves the assertion about motives.

For functoriality, observe that \(g\) preserves \(\kappa\)-compact
objects and put \(I(g)=\Ind(g|_{V^\kappa})\). We claim
\(I(g)\yhat_V\simeq\yhat_{V'}g\). Compare right adjoints on a
representable \(y(v')\) for \(v'\in (V')^\kappa\). If \(h_V\) is
the restricted Yoneda right adjoint to \(c_V\), then
\[
 I(g)^R y(v')\simeq h_V(g^R v'),\qquad
 c_Vh_V(g^Rv')\simeq g^R v'.
\]
Both \(c_V I(g)^R\) and \(g^R c_{V'}\) preserve colimits, so the
comparison is an equivalence everywhere. Taking mates gives the claim.
It induces functors on the quotients and the doubles. The latter
send compact diagonal generators to compact diagonals.

The restricted Yoneda calculation is natural in transformations of
\(g\), and taking mates preserves this naturality. For an exact triangle
of strongly continuous functors the corresponding \(I(g)\) form an
exact triangle, as can be checked on compact generators using the
pointwise triangle in \((V')^\kappa\). Exactness passes to the stable
quotient and the pullback.
\end{proof}

\begin{proposition}\label{prop:realize}
Let \(S\in(\Perf)^\kappa\), \(D\in\Perf\), and
\(V=\Ind(\Calk(D))\). For each
\(\psi\in\pi_0\Hom_N(U(S),\Uc(V))\) there is an exact functor
\(h\colon S\to(\Lambda V)^\omega\) such that
\begin{equation}\label{eq:realize}
   U(h)=\Uc(i_V)\psi
   \quad\text{in }\pi_0\Hom_N\bigl(U(S),U((\Lambda V)^\omega)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Let \(\HH=\underline{\Hom}^{\mathrm{dual}}(\Ind S,V)\) be the internal
Hom of dualizable stable categories. To apply Efimov's evaluation
formula we check both hypotheses. First, \(\Ind S\) is
\(\kappa\)-compact among dualizable stable categories. Indeed,
\(S\) is \(\kappa\)-compact in \(\Perf\), and the inclusion of compactly
generated categories into dualizable categories has a right adjoint
preserving filtered colimits \cite[\S1.5, p.~18]{Ef}.
Second, \(V\) is the presentable Calkin category of \(\Ind D\), hence
formally \(\kappa\)-injective by \cite[Theorem~4.15]{Ef}.
Equation~(4.20) in the proof of \cite[Theorem~4.3(i)]{Ef} now gives
the equivalence
\[
   \Kcont(\HH)\xrightarrow{\ \simeq\ }\Hom_N(U(S),\Uc(V))
\]
induced by evaluation.

Let \(x\in K_0^{\mathrm{cont}}(\HH)\) correspond to \(\psi\).
By Lemma~\ref{lem:stable-double} the image of \(x\) along \(i_{\HH}\)
lies in \(K_0((\Lambda\HH)^\omega)\). Choose an object
\(t\in(\Lambda\HH)^\omega\) representing it. A single object suffices
because \([t_0]-[t_1]=[t_0\oplus\Sigma t_1]\) in the Grothendieck
group of a stable category.

For \(s\in S\), evaluation \(\ev_s\colon\HH\to V\) is strongly
continuous. Insertion of \(s\) is strongly continuous since \(s\) is
compact in \(\Ind S\), and internal-Hom evaluation is a morphism of
dualizable stable categories. The assignment \(s\mapsto\ev_s\) is exact.
By Lemma~\ref{lem:stable-double} we get a biexact pairing
\[
  (\Lambda\HH)^\omega\times S\longrightarrow(\Lambda V)^\omega,
      \qquad (a,s)\longmapsto\Lambda(\ev_s)(a).
\]
In particular \(h(s)=\Lambda(\ev_s)(t)\) defines an exact functor.

To compute its motive, extend the pairing to the tensor product of
the Ind-completions. The extension \(\widetilde{\ev}\) is strongly
continuous because it preserves compact objects on tensor generators.
Its restriction along \(i_{\HH}\otimes\id_{\Ind S}\) is \(i_V\circ\ev\).
Regard \(x\) as a map from the motivic unit to \(\Uc(\HH)\), so
\([t]=\Uc(i_{\HH})x\). Functoriality of the tensor pairing on motives
gives
\[
 \begin{aligned}
 U(h)&=\Uc(\widetilde{\ev})\bigl([t]\otimes\id_{U(S)}\bigr)\\
     &=\Uc(i_V)\,\Uc(\ev)\bigl(x\otimes\id_{U(S)}\bigr)
       =\Uc(i_V)\psi .
 \end{aligned}\qedhere
\]
\end{proof}

\section{An additive index for a boundary map}\label{sec:double}

Proposition~\ref{prop:realize} gives a functor with values in a stable
double. To apply the index, we must extend the comparison functor
\(b_1\) from the second axis to this double. We do so by exhibiting
the stable double and its additive analogue as pushouts of the same
form.

For \(A\in\Add\), write \(\Ps A\) for the category of spherical
presheaves, the free sifted-colimit completion preserving finite sums.
Let \(\Pc\) denote the continuous prestable motive, so
\(\Pc(\Ps A)\simeq P(A)\). We will use \emph{connective internal
localizations}. These are localizations with colimit-preserving right
adjoints for which the unit on each connective object has connective
fiber in the stabilization \cite[Definition~3.16]{LLS}. In particular,
an additive Karoubi projection induces such a localization on spherical
presheaves \cite[Remark~3.41]{LLS}.

\topic{The additive double}
Define
\[
  L(A)=\bigl(\Ps(A^+)\times_{\Ps(QA)}\Ps(A^+)\bigr)^{\cproj},
\]
where the superscript denotes compact projective objects. The pullback
is compact projectively generated by \cite[Proposition~3.15]{LLS}.
Let \(j_0,j_1\colon A\to L(A)\) be the two axes, in that order, and
let \(\delta\colon A^+\to L(A)\) be the diagonal. The first projection
of the pullback is a localization onto \(\Ps(A^+)\) with kernel
\(\Ps A\) on the second axis. By \eqref{eq:swindle} this gives
\begin{equation}\label{eq:axis}
   P(j_1)\colon P(A)\xrightarrow{\ \simeq\ }P(L(A)).
\end{equation}

\begin{lemma}\label{lem:pushout}
There are natural pushout presentations in \(\Add\) and \(\Perf\),
respectively,
\begin{align}
   L(A)&\simeq A^+\sqcup_A(A\oplus A),\label{eq:add-push}\\
   (\Lambda\Ind D)^\omega&\simeq D^+\sqcup_D(D\oplus D)
                        \qquad(D\in\Perf).\label{eq:st-push}
\end{align}
In each pushout the map to the direct sum is the diagonal.
The two summands map to the two axes, and the enlargement maps to
the diagonal of the double.
\end{lemma}

\begin{proof}
First consider a strongly continuous localization of presentable stable
categories \(K\xrightarrow{i} I\xrightarrow{q}Q'\), where \(i\) is the
kernel inclusion. Compute the pushout of
\(I\leftarrow K\to K\oplus K\) in left adjoints as a pullback in
right adjoints. The right adjoint to the diagonal is direct sum.
Thus an object of this pushout is an \(m\in I\) together with a
decomposition \(i^Rm\simeq k_0\oplus k_1\) in \(K\).

Given \((x_0,x_1,qx_0\simeq z\simeq qx_1)\) in \(I\times_{Q'}I\), set
\begin{equation}\label{eq:comparison}
  m=x_0\times_{q^Rz}x_1,\qquad
  i^Rm\simeq i^Rx_0\oplus i^Rx_1 .
\end{equation}
The decomposition follows from \(i^Rq^R=0\).
Conversely, a decomposition of \(i^Rm\) determines the pair
\[
  \bigl(m/i(k_1),\ m/i(k_0)\bigr)
\]
over \(qm\), where \(i(k_r)\to m\) is adjoint to the inclusion of the
\(r\)-th summand. These constructions are inverse. In
\eqref{eq:comparison} the fibers of the projections to \(x_0\) and
\(x_1\) are \(ii^Rx_1\) and \(ii^Rx_0\), respectively. In the other
direction the fiber sequence \(ii^Rm\to m\to q^Rqm\) shows that the
two quotients pull back to \(m\). The projections to \(m,k_0,k_1\)
are the right adjoints of the diagonal and the two axes. This also
identifies the structure maps.

For a connective internal localization of the presentable additive
categories under consideration, stabilization gives a localization
as above. The formulas restrict to connective objects. Indeed, the
fibers of the localization units on connective objects are connective,
so \(m\) in \eqref{eq:comparison} is an extension of connective
objects. The inverse uses only cofibers of maps between connective
objects. This computes the corresponding pullback of right adjoints
in the additive case.

Now take \(K=\Ps A\) and \(I=\Ps(A^+)\). Freeness of the spherical
presheaf construction identifies the presentable pushout with spherical
presheaves on the small additive pushout. Taking compact projectives
gives \eqref{eq:add-push}. For \(K=\Ind D\) and \(I=\Ind(D^+)\), the
kernel embedding on compact objects is the inclusion \(D\to D^+\).
Ind-completion carries the small stable pushout to the presentable
one, giving \eqref{eq:st-push}.
\end{proof}

\begin{corollary}\label{cor:exact}
The functor \(L\colon\Add\to\Add\) preserves short exact sequences.
\end{corollary}

\begin{proof}
Given a short exact sequence \(A\to B\to C\), both \((-)^+\) and
\(Q\) preserve it by \cite[Theorem~7.18]{LLS}. In the pullback
description of \(L\), the resulting functors on the enlargements and
quotients are fully faithful on the first arrow, so \(L(A)\to L(B)\)
is fully faithful. In the pushout description \eqref{eq:add-push}
we can take cokernels termwise, since colimits commute with colimits.
The cokernel is \(L(C)\). A fully faithful inclusion followed by its
cokernel in \(\Add\) is an additive Karoubi sequence
\cite[Remark~3.39]{LLS}.
\end{proof}

\begin{proposition}\label{prop:lift}
Let \(C\in(\Add)^\kappa\), \(B\in\Add\), and
\(f\colon P(C)\to\Sigma P(B)\). Use the sequences of
Section~\ref{sec:unit} for \(B\) and put \(A=L(A_1)\), with its
induced shift. There is an additive functor
\(u\colon C\to\T(A,\sigma)_{\ad}\) such that
\begin{equation}\label{eq:boundary}
   \lambda_A P(u)=H(j_1)f
     \quad\text{in }\pi_0\Hom_M(P(C),H(A,\sigma)),
\end{equation}
where \(H(A_1,\sigma)\simeq\Sigma P(B)\) as in \eqref{eq:towers}.
\end{proposition}

\begin{proof}
Set \(S=\Stab C\) and \(V=\Ind D_1\). Since \(S\) is
\(\kappa\)-compact and \(D_1=\Calk(D_0)\), Proposition~\ref{prop:realize}
applies to the class \(\psi=Ff\colon U(S)\to U(D_1)\) under
\eqref{eq:towers}. Let \(h\colon S\to(\Lambda V)^\omega\) be
the resulting functor.

Use \eqref{eq:st-push} to construct
\(b_L\colon(\Lambda V)^\omega\to\T(A,\sigma)\).
On \(D_1^+\) take \(\T(\delta)b_1^+\), where
\(\delta\colon A_1^+\to L(A_1)\) is the diagonal.
On the two copies of \(D_1\) take \(\T(j_0)b_1\) and \(\T(j_1)b_1\).
The restrictions agree on \(D_1\) because
\(\delta|_{A_1}\simeq j_0\oplus j_1\) canonically and equivariantly.
In particular,
\[
   b_L i_V|_{D_1}\simeq \T(j_1)b_1 .
\]
Define \(u\) by restricting \(b_L h\) to \(C\subset S\).
By the universal property of \(\Stab C\), stable evaluation carries
\(FP(u)\) to \(U(b_L h)\). Using Proposition~\ref{prop:index},
\eqref{eq:realize} and naturality of the index, we obtain
\[
 \begin{aligned}
   F(\lambda_A P(u))
     &=\ell_A U(b_L)\Uc(i_V)\psi\\
     &=FH(j_1)\,\ell_{A_1}U(b_1)\psi\\
     &=F\bigl(H(j_1)f\bigr),
 \end{aligned}
\]
where the last equality uses Lemma~\ref{lem:b} at \(n=1\).

To detect this equality in \(M\), it suffices to know the unit on
the common target. By \eqref{eq:axis}, \(H(j_1)\) is an equivalence,
and by \eqref{eq:towers} and \eqref{eq:swindle} we have
\[
  H(A,\sigma)\simeq H(A_1,\sigma)\simeq\Sigma P(B)\simeq P(QB).
\]
Thus the target is represented. Proposition~\ref{prop:unit} and
adjunction give the required equivalence on mapping spectra into it,
proving \eqref{eq:boundary}.
\end{proof}

\section{Representing the fiber of a boundary map}\label{sec:fiber}

We have expressed the boundary map as an index. We now realize that
index by a map of diagrams of additive categories. Pulling back the
diagrams will allow us to compute the fiber in motives.

\Needspace{7\baselineskip}
In this section the presentable additive categories are dualizable
and the morphisms are internal left adjoints, that is, left adjoints
whose right adjoints preserve colimits. For such a category \(\BB\),
the motive \(\Pc(\BB)\) is represented by a small additive category
\cite[Proposition~7.27]{LLS}. Connective internal localizations are
preserved by pullback in dualizable additive categories, and the
underlying presentable categories compute the pullbacks
\cite[Corollary~3.13]{LLS}. The two localization sequences in such
a pullback have the same kernel. Applying \(\Pc\) therefore gives a
cartesian square.

\begin{lemma}\label{lem:cone}
For every internal left adjoint \(a\colon\BB\to\CC\) there is a
dualizable additive category \(\VV(a)\) and an internal left adjoint
\(\CC\to\VV(a)\) inducing the canonical map
\[
  \Pc(\CC)\longrightarrow\cofib\bigl(\Pc(a)\bigr).
\]
\end{lemma}

\begin{proof}
Following the proof of \cite[Proposition~7.27]{LLS}, put
\[
  I_{\ad}(\BB)=\Ps(\BB^\kappa),\qquad
  S_{\ad}(\BB)= I_{\ad}(\BB)/\BB ,
\]
where the embedding of \(\BB\) is the fully faithful left adjoint to
colimit. The quotient map is a connective internal localization.
The swindle on \(\BB^\kappa\) gives \(\Pc(I_{\ad}(\BB))\simeq 0\),
so \(\Pc(S_{\ad}(\BB))\simeq\Sigma\Pc(\BB)\).

Since \(a\) preserves \(\kappa\)-compact objects, we have an extension
\(I_{\ad}(a)=\Ps(a|_{\BB^\kappa})\). It intertwines the two left
adjoints to colimit. Indeed, for the colimit functors \(c_{\BB}\) and
\(c_{\CC}\), the comparison
\(c_{\BB} I_{\ad}(a)^R\simeq a^R c_{\CC}\) identifies both sides on
a representable \(y(c)\) with \(a^R(c)\). This uses the fact that the
restricted Yoneda presheaf of \(a^R(c)\) has colimit \(a^R(c)\).
Both sides preserve colimits. Passing to left adjoints gives the
compatibility, hence a functor \(S_{\ad}(a)\) on the quotients and
a map of localization sequences.

Form the pullback
\[
  \VV(a)=S_{\ad}(\BB)\times_{S_{\ad}(\CC)} I_{\ad}(\CC).
\]
The projection to \(S_{\ad}(\BB)\) has kernel \(\CC\).
Applying \(\Pc\) to the square gives
\[
  \Pc(\VV(a))\simeq
    \fib\bigl(\Sigma\Pc(\BB)\xrightarrow{\Sigma\Pc(a)}
                      \Sigma\Pc(\CC)\bigr)
    \simeq \cofib\bigl(\Pc(a)\bigr).
\]
Comparing the two localization sequences identifies the kernel
inclusion \(\CC\to\VV(a)\) with the cofiber map under this equivalence.
\end{proof}

For a diagram \(\DD=(\DD_0\to\DD_1\leftarrow\DD_2\to\DD_3)\) define
\begin{equation}\label{eq:theta}
 \Theta(\DD)=
  \cofib\Bigl(\Pc(\DD_0)\longrightarrow
        \Pc(\DD_1)\sqcup_{\Pc(\DD_2)}\Pc(\DD_3)\Bigr).
\end{equation}

\begin{lemma}\label{lem:theta}
For every such diagram there is an \(E\in\Add\) with
\(P(E)\simeq\Theta(\DD)\).
\end{lemma}

\begin{proof}
First realize a motivic pushout together with its two structure maps.
For a span \(\BB\xleftarrow{a}\mathcal K\xrightarrow{b}\CC\),
apply Lemma~\ref{lem:cone} to the functor
\[
 \mathcal K\oplus\mathcal K\longrightarrow
 \BB\oplus\CC\oplus\mathcal K,\qquad
 (x,y)\longmapsto (ax,by,x\oplus y).
\]
To compute its cofiber in motives, write \(A_*=\Pc(a)\) and
\(B_*=\Pc(b)\). Use coordinates \((x,s)=(x,x+y)\) in the source,
then subtract \(B_*s\) from the second target coordinate. The map
becomes
\[
   (x,s)\longmapsto (A_*x,-B_*x,s).
\]
The identity on the last summand contributes zero to the cofiber.
What remains is the pushout of the motivic span, and the target
coordinate change fixes both inclusions from \(\BB\) and \(\CC\).

Apply this construction to the span in \eqref{eq:theta}.
Composing the arrow from \(\DD_0\) to \(\DD_1\) with the first
inclusion into the category just constructed gives an internal left
adjoint. A second application of Lemma~\ref{lem:cone} realizes its
motivic cofiber. Finally \cite[Proposition~7.27]{LLS} represents
the resulting continuous motive by a small additive category.
\end{proof}

\begin{theorem}\label{thm:fiber}
Let \(C\) be \(\omega_1\)-compact in \(\Add\), and let \(B\) be
any object of \(\Add\). For every map \(f\colon P(C)\to\Sigma P(B)\)
in \(M\), there is a small idempotent-complete additive category \(E\)
and an equivalence \(P(E)\simeq\fib(f)\).
\end{theorem}

\begin{proof}
Take \(A=L(A_1)\), its shift \(\sigma\), and
\(u\colon C\to\T(A,\sigma)_{\ad}\) from Proposition~\ref{prop:lift}.
We construct a map of diagrams whose image under \(\Theta\) is
\(\lambda_A P(u)\), then pull it back along a diagram with zero motive
in every position.

\step{A diagram for the target}
For any \(A\) with automorphism \(\sigma\), put
\[
 \diagR(A)=\Ps\Bigl(
   A\xrightarrow{(\sigma,\id)} A^2
    \xleftarrow{\gr}\Fl_2 A\xrightarrow{\middleterm} A
 \Bigr),
\]
with \(\Ps\) applied termwise. Taking graded pieces is a motivic
equivalence under which the middle term corresponds to addition.
Thus the map defining \(\Theta(\diagR(A))\) is \(1+P(\sigma)\), and
\(\Theta(\diagR(A))\simeq H(A,\sigma)\).

\step{A diagram for the source}
Use \(W,J\) from Section~\ref{sec:index}. By Lemma~\ref{lem:quot},
\(\Ps W\to\Ps(\T(A,\sigma)_{\ad})\) is a connective internal
localization with kernel \(\JJ=\Ps J\). Pull it back along \(\Ps u\)
to form
\[
   \EE=\Ps C\times_{\Ps(\T(A,\sigma)_{\ad})}\Ps W.
\]
Then \(\EE\to\Ps C\) has kernel \(\JJ\). For the diagram
\(\DD=(\JJ\xrightarrow{\id}\JJ\xleftarrow{\id}\JJ\to\EE)\)
we obtain
\(\Theta(\DD)\simeq\cofib(\Pc(\JJ)\to\Pc(\EE))\simeq P(C)\).

\step{The map of diagrams}
Let \(p\colon\EE\to\Ps W\) be the projection and let
\(d\colon J\to\Fl_2 A\) be the filtration
\(\sigma z\to v|_J\to z\) of \eqref{eq:filtration}.
The following diagram defines \(\DD\to\diagR(A)\).
We suppress the extensions by \(\Ps\) in the arrow labels.
\[
\begin{tikzcd}[column sep=large,row sep=large]
  \JJ \arrow[r,"\id"] \arrow[d,"z"'] &
  \JJ \arrow[d,"{(\sigma z,z)}"] &
  \JJ \arrow[l,"\id"'] \arrow[r] \arrow[d,"d"] &
  \EE \arrow[d,"v p"]\\
  \Ps A \arrow[r,"{(\sigma,\id)}"'] &
  \Ps(A^2) &
  \Ps(\Fl_2 A) \arrow[l,"\gr"] \arrow[r,"\middleterm"'] &
  \Ps A .
\end{tikzcd}
\]
Indeed, \(\gr d=(\sigma z,z)\) and \(\middleterm d=v|_J\).
The induced map on cofibers uses exactly the homotopy in
Proposition~\ref{prop:index} identifying the middle term with the
sum of its graded pieces in motives. The pullback defining \(\EE\)
induces \(P(u)\) on the quotients. Thus the map under \(\Theta\) is
\(\lambda_A P(u)\).

\step{A pullback computing the fiber}
Set \(A'=L(A_0^+)\). Applying Corollary~\ref{cor:exact} to
\(A_0\to A_0^+\to A_1\) shows that \(A'\to A\) is a Karoubi
projection. Moreover, \(P(A')\simeq P(A_0^+)\simeq 0\) by
\eqref{eq:axis} and the swindle.

Each component of \(\diagR(A')\to\diagR(A)\) is a connective internal
localization by \cite[Remark~3.41]{LLS} once we check that the
split-filtration construction preserves Karoubi sequences. The two
step inclusions generate split two-step filtrations under finite sums
and retracts. The mapping objects between steps are the corresponding
mapping objects of the coefficient category in the allowed triangular
positions and zero in the remaining position. Hence \(\Fl_2(-)\) is
tensoring in \(\Add\) with the idempotent-complete additive envelope
of the two-vertex arrow. It preserves cokernels, and the description
of mapping objects shows that it preserves fully faithful inclusions.
It therefore preserves Karoubi sequences. By additivity, all four
terms of \(\diagR(A')\) have zero motive.

Finally, form the termwise pullback
\(\DD\times_{\diagR(A)}\diagR(A')\). Each square becomes cartesian
in motives because the two localization sequences have a common
kernel. The pushout and cofiber in \eqref{eq:theta} define an exact
operation on diagrams in the stable category \(M\). Consequently
\[
 \Theta\bigl(\DD\times_{\diagR(A)}\diagR(A')\bigr)
   \simeq\fib\bigl(\lambda_A P(u)\bigr)
   \simeq\fib(f).
\]
The last equivalence follows from \eqref{eq:boundary} and the
equivalence \(H(j_1)\). Lemma~\ref{lem:theta} represents the left
side, as required.
\end{proof}

\section{Extensions and the connective part}\label{sec:extensions}

Let \(\RR\subset M^\kappa\) be the full subcategory of
\(\kappa\)-compact objects that are retracts of represented motives.
We will show that every connective motive is a \(\kappa\)-filtered
colimit of objects of \(\RR\). This is where we use the compactness
hypothesis on the source of the boundary map in
Theorem~\ref{thm:fiber}.

We first record two compactness facts. If \(X\in\RR\) is a retract
of \(P(B)\), we can choose \(B\in(\Add)^\kappa\). Indeed, express
\(B\) as a \(\kappa\)-filtered colimit of \(\kappa\)-compact additive
categories. Since \(P\) is finitary, the section \(X\to P(B)\)
factors through the motive of one stage. Composing the map from that
stage with the retraction gives the desired retraction.

Conversely, \(P(C)\) is \(\kappa\)-compact for every
\(C\in(\Add)^\kappa\). In the presheaf presentation
\cite[Remark~7.6]{LLS}, the spectral Yoneda object of \(C\) is a
retract of a \(\kappa\)-small filtered colimit of the corresponding
objects for compact inputs. It is therefore \(\kappa\)-compact before
localization. The localization is generated by maps between
\(\kappa\)-compact objects and hence preserves their
\(\kappa\)-compactness. The motives of compact inputs and their shifts
detect equivalences in \(M\).

\begin{proposition}\label{prop:ind}
The inclusion \(\RR\hookrightarrow M\) induces a fully faithful
colimit-preserving functor
\(\Ind_\kappa(\RR)\to M\) with essential image \(M_{\geq 0}\).
\end{proposition}

\begin{proof}
\emph{Closure of \(\RR\) under extensions.}
Consider a cofiber sequence \(X\to Y\to Z\) with \(X,Z\in\RR\)
and boundary \(z\colon Z\to\Sigma X\). Choose retractions of
\(P(B)\) onto \(X\) and of \(P(C)\) onto \(Z\) with \(C\)
\(\kappa\)-compact. Extend the boundary to
\[
   P(C)\longrightarrow Z\xrightarrow{z}\Sigma X
                           \longrightarrow\Sigma P(B)
\]
using the projection onto \(Z\) and the suspended section of \(X\).
The section of \(Z\) and the projection onto \(\Sigma X\) exhibit
\(z\) as a retract of
this composite in the arrow category. Taking fibers and using
Theorem~\ref{thm:fiber} shows that \(Y\) is a retract of a
represented motive. Since \(M^\kappa\) is stable, \(Y\) is also
\(\kappa\)-compact. Thus \(Y\in\RR\).

\step{Closure under \(\kappa\)-small colimits}
Suspension preserves \(\RR\) by \eqref{eq:swindle}. The cofiber of
\(X\to Y\) in \(\RR\) is an extension of \(\Sigma X\) by \(Y\),
so \(\RR\) is closed under finite colimits. For a countable family
of presenting categories, finite additivity and the filtered colimit
over finite subsets give
\[
   P\Bigl(\bigoplus_i B_i\Bigr)\simeq\bigoplus_iP(B_i).
\]
A countable sum of retracts of the \(P(B_i)\) is therefore a retract
of a represented motive. A countable sum of \(\kappa\)-compact objects
is still \(\kappa\)-compact. Sequential colimits can be formed as
cofibers of \(1-\mathrm{shift}\) on countable sums, so they also
belong to \(\RR\). Simplicial replacement and the skeletal filtration
of a realization now give closure under all \(\kappa\)-small colimits.

It follows that \(\Ind_\kappa(\RR)\to M\) is fully faithful by
\(\kappa\)-compactness. It preserves colimits because it preserves
\(\kappa\)-small colimits on \(\RR\) and \(\kappa\)-filtered colimits
on the completion. Write \(\DD\) for its essential image.

\step{Closure of \(\DD\) under extensions}
Let \(z\colon Z\to\Sigma X\) with \(X,Z\in\DD\).
We will write \(z\) as a filtered colimit of boundary maps between
objects of \(\RR\). Let \(\mathcal I_z\) be the category of commutative
squares
\[
\begin{tikzcd}[column sep=large,row sep=large]
 a \arrow[r,"\alpha"] \arrow[d,"w"'] & \Sigma b \arrow[d,"\Sigma v"]\\
 Z \arrow[r,"z"'] & \Sigma X
\end{tikzcd}
\qquad a,b\in\RR,\quad v\colon b\longrightarrow X,
\]
with the homotopy in the square included in the data.
This category admits \(\kappa\)-small colimits, computed on
\(a,b\) and the specified square, so it is \(\kappa\)-filtered.
We check that its projections to \(\RR_{/X}\) and \(\RR_{/Z}\)
are final.

The projection to \(\RR_{/X}\) has a left adjoint, given by setting
\(a=0\), and is therefore final.

The projection to \(\RR_{/Z}\) is a cartesian fibration by
precomposition. Fix \(w\colon a\to Z\). For each \(v\colon b\to X\)
the possible choices of the top arrow and the homotopy form the space
\[
  L_w(v)=\fib_{zw}\bigl(\Map_M(a,\Sigma b)
       \xrightarrow{(\Sigma v)_*}\Map_M(a,\Sigma X)\bigr).
\]
The fiber category over \(w\) is the category of elements of
\(L_w\colon\RR_{/X}\to\mathrm{Spaces}\). Its groupoid completion
is therefore \(\colim_{v\in\RR_{/X}}L_w(v)\).
Since \(X\) is in the Ind-completion, \(\RR_{/X}\)
is \(\kappa\)-filtered and its canonical diagram has colimit \(X\).
The \(\kappa\)-compactness of \(a\) gives
\[
  \colim_{(b\to X)\in\RR_{/X}}\Map_M(a,\Sigma b)
      \xrightarrow{\ \simeq\ }\Map_M(a,\Sigma X).
\]
Filtered colimits of spaces commute with the fiber over \(zw\).
Thus the colimit of the lift spaces is contractible.

In the comma
category of the projection under \(w\), cartesian transport is right
adjoint to the inclusion of this fiber. The comma category therefore
also has contractible groupoid completion, proving finality.

The two finality assertions show that \(z\) is the
\(\kappa\)-filtered colimit of the arrows \(\alpha\colon a\to\Sigma b\).
Each \(\fib(\alpha)\) is an extension of \(a\) by \(b\) and hence
lies in \(\RR\). Exactness of filtered colimits gives
\[
   \fib(z)\simeq\colim_{\mathcal I_z}\fib(\alpha)\in\DD.
\]

\step{Identification of the image}
Every \(P(B)\) belongs to \(\DD\) by \(\kappa\)-filtered approximation
of \(B\). Closure under colimits and extensions gives
\(M_{\geq 0}\subseteq\DD\). Conversely, the connective part contains
all represented motives and is closed under retracts, so it contains
\(\RR\). Closure under colimits gives \(\DD\subseteq M_{\geq 0}\).
\end{proof}

\Needspace{20\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(C\in(\Add)^\kappa\), the stable envelope \(\Stab C\) is
\(\kappa\)-compact. By \cite[Proposition~5.1]{RSW},
\(FP(C)\simeq U(\Stab C)\) is \(\kappa\)-compact in \(N\).
For a \(\kappa\)-filtered diagram \((Y_i)\) in \(N\), adjunction
therefore gives
\[
 \begin{aligned}
 \Hom_M\bigl(P(C),G\colim_i Y_i\bigr)
    &\simeq \Hom_N\bigl(FP(C),\colim_i Y_i\bigr)\\
    &\simeq \colim_i\Hom_M(P(C),GY_i)\\
    &\simeq \Hom_M\bigl(P(C),\colim_i GY_i\bigr).
 \end{aligned}
\]
Testing on the represented generators and their shifts shows that
\(G\) preserves \(\kappa\)-filtered colimits.

By Proposition~\ref{prop:unit} the unit is an equivalence on represented
motives, hence on their retracts. Since \(GF\) preserves
\(\kappa\)-filtered colimits, Proposition~\ref{prop:ind} gives the unit
equivalence for every \(Y\in M_{\geq 0}\). For any \(X\in M\),
adjunction identifies the comparison of mapping spectra with
\[
  \Hom_M(X,Y)\xrightarrow{\Hom_M(X,\eta_Y)}\Hom_M(X,GFY).
\]
This is an equivalence. Taking underlying mapping spaces for
\(X\in M_{\geq 0}\) answers \cite[Question~7.31]{LLS}.
\end{proof}

\section*{Provenance}
\pdfbookmark[1]{Provenance}{provenance}
ChatGPT (OpenAI) developed the proof and drafted the manuscript in a
research session on Question~7.31 of Levy, Liang and
Sosnilo. OpenAI Codex revised the exposition and prepared the
\LaTeX{} source for this version.

\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup

\begin{thebibliography}{RSW25}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\bibitem[BGT13]{BGT}
Andrew J. Blumberg, David Gepner and Gon\c{c}alo Tabuada,
\emph{A universal characterization of higher algebraic \(K\)-theory},
Geom. Topol. \textbf{17} (2013), 733--838.
\arxiv{1001.2282}.

\bibitem[Ef25]{Ef}
Alexander I. Efimov,
\emph{Rigidity of the category of localizing motives},
2025. \arxiv{2510.17010v1}.

\bibitem[ES21]{ES}
Elden Elmanto and Vladimir Sosnilo,
\emph{On nilpotent extensions of \(\infty\)-categories and the cyclotomic trace},
2021. \arxiv{2010.09155v3}.

\bibitem[LLS26]{LLS}
Ishan Levy, Jiacheng Liang and Vladimir Sosnilo,
\emph{Dualizable additive categories},
2026. \arxiv{2608.04898v1}.

\bibitem[RSW25]{RSW}
Maxime Ramzi, Vladimir Sosnilo and Christoph Winges,
\emph{Every motive is the motive of a stable \(\infty\)-category},
2025. \arxiv{2503.11338v1}.
\end{thebibliography}
\end{document}